\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm{d}}
\title{Coherent retention versus complete homodyne of a Poisson parity record}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compare two receivers of exactly the same vacuum Markov parity output during Ramsey sensing with hidden Poisson sensor flips. Neither receiver changes the sensor controls during sensing. At fixed duration \(T\), jump rate \(\gamma>0\), and nonzero calibrated frequency \(\Omega\), the optimal offline use of the complete aligned homodyne waveform loses \(2\zeta(3)\Omega^2\gamma T/\kappa^2\) visibility to leading order as the measurement strength \(\kappa\) grows. A receiver retaining a coherent part of the output loses at most \(\Omega^2\gamma T/\kappa^2\) to leading order. The exact homodyne coefficient uses the classical Rubin--Song moment; an elementary bound with coefficient \(3/2\) already proves strict separation from the constructive coherent coefficient \(1\). The comparison uses deterministic terminal corrections on every trial, and neither asserts quantum optimality nor models a particular receiver circuit.
\end{abstract}

\section{The port and the visibility functional}
Use \(\hbar=1\). A sensor \(S\) and noiseless reference qubit \(R\) start in \((|00\rangle+|11\rangle)/\sqrt2\). During \([0,T]\) the sensing Hamiltonian is \(H=\Omega Z_S/2\). Independently of the vacuum field, hidden instantaneous \(X_S\) flips follow a Poisson process \(N_t\) of fixed rate \(\gamma>0\). This is also the random-unitary dilation of the corresponding Markov flip term, with no access to its record. Put \(X(t)=(-1)^{N_t}\). The monitored vacuum port has unit scattering and coupling \(L=\sqrt\kappa Z_S Z_R/2\). The two cohorts use the same initial state, port strength, time interval, Hamiltonian and flip law. They both measure terminal parity and apply the indicated \(X_S\) if necessary. Beyond this, the only qubit action is a terminal logical phase depending on the receiver record. No feedback, extra bath, postselection, or joint receiver measurement with the logical qubit is permitted.

For a fixed path the two logical branches have the same instantaneous parity \(X(t)\). The scalar field increments are the normalized Weyl displacements of real amplitude \(\sqrt\kappa X(t)/2\) on their temporal slices. They yield the coherent state \(\lvert f_X\rangle\), \(f_X(t)=\sqrt\kappa X(t)/2\), on \(\mathcal F(L^2[0,T])\), with no relative logical phase. The restored logical vector is
\[
 \frac{e^{-i\Omega A/2}|00\rangle+e^{i\Omega A/2}|11\rangle}{\sqrt2},
 \qquad A=\int_0^T X(t)\,\dd t .
\]
The physical state is the Poisson mixture of these pathwise products, with the terminal parity available as an additional flag. For any receiver outcome \(Y\) including the flag, the normalized off-diagonal element is \(C(Y)=\mathbb E(e^{-i\Omega A}\mid Y)\). Terminal phases maximize deterministic ensemble visibility to \(V=\mathbb E|C(Y)|\). More information can only increase this value by conditional Jensen. A report \(\widehat A\) and its corresponding phase give at least \(1-\Omega^2\mathbb E(\widehat A-A)^2/2\) by the cosine inequality. The complete aligned homodyne record is
\(\dd Y_t=\sqrt\kappa X(t)\,\dd t+\dd W_t\).
All nonlinear offline processing and independent randomization are allowed. Other instantaneous quadrature choices on this real output can be simulated from the aligned record by a cosine weighting and an independent Wiener contribution, with adaptive phases chosen using the simulated past. This observation is not a restriction on general coherent field POVMs.

\begin{theorem}
With \(T,\gamma>0\) and \(\Omega\ne0\) fixed, let \(V_{\rm hom}\) optimize terminal phases given the full homodyne record. At \(\kappa\to\infty\),
\[
 \frac{\kappa^2(1-V_{\rm hom})}{\Omega^2\gamma T}\longrightarrow 2\zeta(3).
\]
There is an allowed receiver of the same field, retaining a coherent part, with
\[
 \limsup_{\kappa\to\infty}
 \frac{\kappa^2(1-V_{\rm coh,constructed})}{\Omega^2\gamma T}\le1.
\]
Without evaluating the exact classical moment, the liminf for homodyne is at least \(3/2\), still strictly larger than the constructed coherent coefficient.
\end{theorem}

\section{One change point in a window}
For one flip at \(\tau\) with known orientation, the aligned Gaussian drift for candidate time \(\tau'\) differs by magnitude \(2\sqrt\kappa\) on the intervening interval and zero elsewhere. Around the true time, in the variable \(u=4\kappa(\tau'-\tau)\), the likelihood ratio is exactly \(Z(u)=\exp[B(u)-|u|/2]\) in law, with independent Brownian sides. A uniform-window posterior mean has time error \((4\kappa)^{-1}\bar u_I\), where \(\bar u_I=\int_I uZ(u)\,\dd u/\int_I Z(u)\,\dd u\) for the normalized window around the true time. The whole-line barycenter has zero mean by reflection symmetry and second moment \(16\zeta(3)\), evaluated by Rubin and Song \cite{RS} in the normalization stated explicitly by Dachian \cite[Eqs.~(3)--(4), Model~3 and the discussion before Theorem~1]{Dachian}.

The required uniformity does not follow just from distributional convergence. Couple the intervals to one two-sided process. If \(I\) contains either \([0,1]\) or \([-1,0]\), its denominator is bounded below by the minimum \(D_0\) of the two corresponding integrals. The Brownian supremum bound on compact intervals gives all finite negative moments of \(D_0\). On integer unit blocks \(J_k\), posterior mass is at most \(\min(1,\sup_{J_k}Z/D_0)\). For fixed \(0<p<1/2\), bound this by its untruncated ratio to power \(p\) and use Cauchy--Schwarz. The \(2p\)-moment of \(\sup_{J_k}Z\) decays exponentially in \(|k|\) by the Gaussian exponential moment at the end nearest zero and the one-unit Brownian supremum moment. The expected weighted sum of these bounds with any fixed polynomial weight is finite. It dominates posterior absolute moments and via Jensen gives an integrable envelope, for example for \(|\bar u_I|^4\). The numerator and denominator converge almost surely uniformly as \(I\) contains increasingly large symmetric intervals, since their omitted integrals tend to zero. Dominated convergence gives uniform mean and second-moment convergence with growing normalized distances from both ends. Even positions near an end have one unit interval for large total normalized width and hence bounded scaled second moment. Averaging over a uniform true time in a window of width \(d\) with \(\kappa d\to\infty\) thus gives the Bayesian identity and asymptotic
\begin{equation}\label{eq:single}
 \mathbb E\operatorname{Var}(\tau\mid Y)=\mathbb E(\widehat\tau_{\rm mean}-\tau)^2
       =\frac{\zeta(3)+o(1)}{\kappa^2}.
\end{equation}

An elementary lower bound tests \(s\) against \(s+h\) using the report threshold \(s+h/2\). The sum of the optimal Gaussian errors is \(2\Phi(-\sqrt{\kappa h})\), with \(\Phi\) the standard normal cdf. Integrating over \(s\) in the common allowed interval of length \(d-h\), the two threshold errors are bounded above by \(d\,\Pr(|\widehat\tau-\tau|\ge h/2)\): at each true time the two relevant tails have opposite signs. The squared-error layer-cake formula, using only \(0<h<d\), gives
\[
 \mathbb E(\widehat\tau-\tau)^2\ge
 \int_0^d h(1-h/d)\Phi(-\sqrt{\kappa h})\,\dd h
 =\frac{3/4+o(1)}{\kappa^2}.
\]
Indeed \(\int_0^\infty y\Phi(-\sqrt y)\,\dd y=3/4\) by integrating the positive Gaussian tail and using the fourth moment. The uniform upper bound on the posterior-mean squared risk above did not require the Rubin--Song value.

For a quantum window at strength \(q>0\), the normalized overlap of the two one-jump states is \(e^{-q|\tau-\tau'|/2}\), since the squared real displacement difference is \(q|\tau-\tau'|\). On the closed span the Gram identity defines an isometry sending \(\lvert f_\tau\rangle\) to \(g_a(p)e^{-ip\tau}\) with \(a=q/2\) and \(g_a(p)=\sqrt{a/[\pi(p^2+a^2)]}\). Indeed \(g_a^2\) Fourier-transforms to \(e^{-a|\tau-\tau'|}\). Fourier transform with sign giving location \(+\tau\), followed by the position PVM, pulls back to a POVM on that span. Assigning a fixed report on its orthogonal complement defines a normalized receiver on all possible field inputs. Its equivariant centered untruncated error has variance
\begin{equation}\label{eq:q}
 \int |g_a'(p)|^2\,\dd p=\frac{a}{\pi}\int\frac{p^2}{(p^2+a^2)^3}\,\dd p
       =\frac1{8a^2}=\frac1{2q^2}.
\end{equation}
Clipping to the window cannot increase the squared error for a true time inside it. At distance at least \(d_*\) from both endpoints with \(q d_*\to\infty\), clipping gives bias \(o(1/q)\) uniformly by the first-moment tail of the common rescaled error. This construction does not assume a hardware realization of the POVM.

\section{Converse with the entire homodyne waveform}
Give the receiver, in addition to the waveform, the counts in each of \(M_0=\lceil\sqrt{\kappa T}\rceil\) bins of width \(d=T/M_0\) and all jump times in bins with at least two jumps. The unknown times in the single-jump bins are now conditionally independent uniform variables in their bins. The orientations are fixed by prior counts, Brownian noise increments are independent, and likelihoods and posteriors factor across those bins; all other phases and the terminal parity are known. A single-bin conditional modulus is \(r=|\mathbb E(e^{2i\Omega\tau}\mid\mathrm{record})|\). Two independent posterior draws \(\tau,\tau'\) give \(1-r^2=\mathbb E[1-\cos(2\Omega(\tau-\tau'))\mid\mathrm{record}]\). Since \(|\tau-\tau'|\le d\), the cosine expansion has relative error \(O(\Omega^2d^2)\) against its quadratic term and \(1+r=2+O(\Omega^2d^2)\). Thus
\[
 1-r=2\Omega^2\operatorname{Var}(\tau\mid\mathrm{record})
         (1+O(\Omega^2d^2)).
\]
This is a relative remainder even for very small posterior variance. Let \(\ell_\kappa=\mathbb E(1-r)\). If \(M\) is the number of single-jump bins, the oracle visibility averages \((1-\ell_\kappa)^M\), irrespective of orientations. One has \(\mathbb E M=\gamma T e^{-\gamma d}\) and bounded second moment since \(M\le N_T\). The oracle loss differs from \(\mathbb EM\,\ell_\kappa\) by at most \(\mathbb E[M(M-1)]\ell_\kappa^2/2\). Since \(d\to0,\ \kappa d\to\infty\), \eqref{eq:single} yields the lower coefficient \(2\zeta(3)\) for the actual homodyne loss by refinement monotonicity. Replacing the one-bin evaluation by the Gaussian testing bound gives \(3/2\) instead, and the uniform \(O(\kappa^{-2})\) risk bound still controls the product remainder.

\section{Offline receivers and exceptional paths}
Write \(K=\kappa T\), choose a pilot fraction \(\epsilon=K^{-1/4}\), and take an equal partition with bin width \(w\) between \(C\log K/(\epsilon\kappa)\) and \(2C\log K/(\epsilon\kappa)\), with fixed sufficiently large \(C\) (use the floor of \(T\epsilon\kappa/(C\log K)\) for the bin count). Let \(q=(1-\epsilon)\kappa\). For the coherent receiver a vacuum splitter on the collected output provides a homodyned pilot and the retained main part. Conditional on the path their states are products. For the homodyne-only receiver all processing is classical and offline: from its single stored waveform \(Y\) and independent simulated Wiener path \(B\), use
\[
 Y_{\rm pilot}=\sqrt\epsilon\,Y+\sqrt{1-\epsilon}\,B,\qquad
 Y_{\rm main}=\sqrt{1-\epsilon}\,Y-\sqrt\epsilon\,B .
\]
The conditional noises are independent and their strengths are exactly \(\epsilon\kappa\) and \(q\). No processing changes either sensor's controls during sensing.

Label pilot bins by the sign of their increments. A clean bin (no jump) is mislabelled with probability at most \(e^{-\epsilon\kappa w/2}\), hence uniformly over paths the probability of any clean error is \(O(K^{-4})\) for sufficiently large \(C\). Initially take the piecewise constant labelled trajectory. At each boundary between differing labels place a window of radius \(2w\). If windows overlap or leave \([0,T]\), use the initial estimate. Otherwise refine the indicated step with its indicated orientation, using either the homodyne posterior mean under a uniform window prior or the POVM \eqref{eq:q}; clip to the window. Everywhere else leave the labels unchanged. In either case report \(\widehat A\) by integrating the resulting binary trajectory and use the independent final parity for the stipulated qubit correction. All outcomes have a report, even when the window model is false.

A good path has pairwise separations greater than \(10w\) and no jump within \(5w\) of an endpoint. With no clean error, each true jump then lies in its own correctly oriented window, at distance at least \(w\) from the ends: the step estimate is at one of the two boundaries of the sole dirty bin. Outside the windows the sign is correct. Conditional on the path and pilot, the main observations on these windows are independent by coherent product structure, or by the independent increments of the constructed main Wiener path. Since \(qw\to\infty\), each time error has bias \(o(q^{-1})\) uniformly, and second moment \((\zeta(3)+o(1))/q^2\) in homodyne or at most \(1/(2q^2)\) coherently. The integral error is the signed sum with coefficients of magnitude two. Its conditional square is bounded by
\[
 \frac{4N_T(\zeta(3)+o(1))}{q^2}+N_T^2o(q^{-2})
 \quad\hbox{or}\quad
 \frac{2N_T}{q^2}+N_T^2o(q^{-2}),
\]
respectively, with uniform small terms.

For a bad path without clean error the initial estimate can differ only in dirty bins, of total length at most \(N_T w\). A sign-change boundary touches a dirty bin, apart from the null event of a jump at the boundary of two bins. Every modified point is therefore within \(3w\) of some true jump, even with an incorrect clipped refinement on multiple jumps. Thus \(|\widehat A-A|^2\le C N_T^2 w^2\). Conditional on \(N_T=n\), the jump times are the ordering of \(n\) independent uniforms. A union bound on endpoint strips and nearby pairs gives bad-path probability at most \(C(n+n^2)w/T\). The unconditional exceptional contribution without clean errors is then \(O(w^3)\) by the Poisson fourth moment. This is \(o(\kappa^{-2})\) for fixed \(T\), since \(w=O(\kappa^{-3/4}\log K)\). With a clean error the always-valid bound \(2T\) on the absolute integral error and probability \(O(K^{-4})\) likewise give negligible risk. No event is discarded.

Averaging the good-path estimates uses \(q/\kappa\to1\), \(\mathbb E N_T=\gamma T\), and bounded second moment. The phase inequality in Section~1 yields upper loss coefficients \(2\zeta(3)\) and \(1\), respectively. Together with the converse this proves homodyne optimality within the stipulated readout, but gives only a constructive bound on the quantum side.

\section{Precedents and scope}
The moment in the homodyne benchmark is the Rubin--Song result \cite{RS}, with its normalization explicitly corroborated by Dachian \cite{Dachian}; the independent elementary comparison does not require it. Chen--Ma \cite[Eq.~(4), J1, C5--C8 and S.2]{ChenMa} already use the isolated coherent step family, a homodyne pilot with retained field, and Fourier/covariant position readouts for one onset with unknown amplitude. Their main loss and their resolved quadratic local experiment are not a same-port Poisson multijump Ramsey benchmark. The increment here is the genuine Poisson multijump protocol, uniform treatment of exceptional paths, and complete-homodyne optimal visibility versus a coherent receiver with unchanged sensing controls. Livingston et al.\ \cite[Fig.~3]{Livingston} demonstrate continuous quantum error correction with three transmons, two parity meters, homodyne and real-time feedback, not this ideal two-qubit receiver. Related inverse-square telegraph-noise suppression \cite{Song} is prior; degree alone is not a claim of this work.

The stated result needs the pure flat Markov output with complete access. It does not presume a laboratory spectral filter or a front-end circuit implementing the field POVM. A finite-bandwidth or lossy port changes the underlying displaced field family; no claim for it follows. The limit is at fixed \(\Omega,\gamma,T\), not a long-time rate or a sensitivity bound for an unknown frequency. There is no claim of quantum optimality or of experimental validation.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}